\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{booktabs,array}
\usepackage{needspace}
\definecolor{ink}{HTML}{184D63}
\definecolor{minusc}{HTML}{B4472E}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={Gibbs states of short-range spin glasses in the half-plane at positive temperature},pdfauthor={Yan Ru Pei},pdfkeywords={Edwards-Anderson model, spin glass, half-plane, Gibbs states, metastate, disagreement percolation, Burton-Keane theorem}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\bP}{\mathbf P}
\newcommand{\bE}{\mathbf E}
\newcommand{\bQ}{\mathbf Q}
\newcommand{\cG}{\mathcal G}
\newcommand{\ex}{\operatorname{ex}}
\newcommand{\HH}{\mathbb H}
\newcommand{\fl}[1]{\overline{#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\title{\bfseries Gibbs states of short-range spin glasses\\ in the half-plane at positive temperature}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 24, 2026}
\begin{document}
\maketitle
\begin{abstract}
We consider the Edwards--Anderson Ising spin glass on the half-plane with a free boundary and no field, at any positive temperature. The couplings are independent with a common law, which is arbitrary. We prove that the Gibbs states of boxes with periodic sides and free top and bottom converge in probability, without passing to a subsequence. The limit is either one pure state or an equal mixture of two pure states related by the global spin flip. Every Gibbs state that is chosen in a horizontally translation-covariant way is a mixture of the same two pure states. The number of all pure states is almost surely one, two or infinite. For arbitrary boundary conditions at the sides and the top, which may depend on the couplings, the correlations of even numbers of spins near the free bottom row agree with those of the limit, up to an error that tends to zero, at all but a vanishing fraction of the horizontal positions. At zero temperature, Arguin, Damron, Newman and Stein proved in 2010 that the corresponding limit is a single pair of ground states. We follow their planar argument. In place of the theorem of Newman and Stein on ground states in the full plane we use the Burton--Keane theorem for the overlap of two replicas, together with van den Berg's disagreement percolation. The results do not decide whether there is long-range order, because the two pure states may coincide, and they do not exclude infinitely many pure states. They do not apply to the full plane or to zero temperature.
\end{abstract}

\section{Introduction}

\subsection{Setting}

Let \(\HH=\Z\times\{0,1,2,\dots\}\) with nearest-neighbour edges \(E(\HH)\). We write sites as \((x,y)\), call \(y\) the height and the sites with \(y=0\) the bottom row. The couplings \(J=(J_e)\) are real random variables indexed by \(E(\HH)\), and \(0<\beta<\infty\) is fixed. For a finite set \(\Delta\subset\HH\) and a configuration \(\tau\in\{-1,1\}^{\HH}\) let
\begin{equation}\label{eq:spec}
 \gamma_{\Delta,J}(\sigma_\Delta\mid\tau)=\frac1Z\exp\Bigl(\beta\sum_{\{u,v\}\cap\Delta\neq\emptyset}J_{uv}\sigma_u\sigma_v\Bigr),\qquad \sigma=\tau\text{ off }\Delta ,
\end{equation}
where the sum is over the edges of \(\HH\) with at least one end in \(\Delta\). The bottom row is free, since there are no edges below it, and there is no field. Let \(\cG_J\) be the set of Gibbs states, that is, of the probability measures on \(\{-1,1\}^{\HH}\) which satisfy the DLR equations for \((\gamma_{\Delta,J})\), and let \(\ex\cG_J\) be the set of its extreme points, the \emph{pure states}. The image \(\fl\alpha\) of a state \(\alpha\in\cG_J\) under the global flip \(\sigma\mapsto-\sigma\) is again in \(\cG_J\). The \emph{flip orbit} of \(\alpha\) is \(\{\alpha,\fl\alpha\}\). It may have only one element.

Let \(\theta\) be the shift by one step along the bottom row, acting on couplings, configurations and measures. We assume
\begin{enumerate}
\item[(H1)] the law of \(J\) is invariant under \(\theta\);
\item[(H2)] \(\sup_{e}\Prob(|J_e|>R)\to0\) as \(R\to\infty\).
\end{enumerate}
Independent and identically distributed (i.i.d.)\ couplings satisfy both, whatever their common law on \(\R\) is. This is the Edwards--Anderson model \cite{EA} on the half-plane. We need no symmetry, continuity or moment condition on the law. In particular \(\pm J\) couplings, diluted couplings and ferromagnetic couplings are included.

\subsection{Results}

\begin{theorem}\label{th:pair}
Assume \textup{(H1)}, \textup{(H2)} and \(0<\beta<\infty\). Let \((J,\alpha,\alpha')\) be random with a law invariant under \(\theta\), and suppose that almost surely \(\alpha,\alpha'\in\ex\cG_J\). Then almost surely \(\alpha'=\alpha\) or \(\alpha'=\fl\alpha\).
\end{theorem}

The pair \((\alpha,\alpha')\) need not be independent given \(J\). For the next result let \(\Lambda_n=[-n,n]\times[0,2n]\) with free top and bottom and periodic sides, where the edge that joins \((n,y)\) to \((-n,y)\) has the coupling of \(\{(n,y),(n+1,y)\}\). Let \(\Gamma_{n,J}\) be the Gibbs measure on \(\Lambda_n\), extended to \(\HH\) by plus spins outside \(\Lambda_n\). It is a function of \(J\), and the extension has no effect on limits.

\Needspace{8\baselineskip}
\begin{theorem}\label{th:limit}
Let \(J\) be i.i.d.\ and \(0<\beta<\infty\). There is a measurable map \(J\mapsto\Gamma_J\), defined for almost every \(J\) and with \(\Gamma_J\in\cG_J\), such that
\[
 \Gamma_{n,J}(f)\longrightarrow\Gamma_J(f)\quad\text{in probability as }n\to\infty
\]
for every function \(f\) of finitely many spins. For almost every \(J\) there is a pure state \(\alpha_J\) with \(\Gamma_J=\frac12(\alpha_J+\fl\alpha_J)\).
\end{theorem}

In the language of metastates \cite{AW,NS96,NS97}, the metastate for these volumes does not depend on a subsequence and is carried by one Gibbs state, which is pure if \(\alpha_J=\fl\alpha_J\) and an equal mixture of a flip pair otherwise. Almost surely, which of the two cases occurs does not depend on \(J\). The event \(\{\alpha_J=\fl\alpha_J\}\) is invariant under \(\theta\), so by ergodicity it has probability \(0\) or \(1\) for each \(\beta\) and each law of the couplings.

\begin{corollary}\label{co:cov}
Let \(J\) be i.i.d.\ and \(0<\beta<\infty\). Let \((J,\Gamma)\) be random with \(\Gamma\in\cG_J\) almost surely and a law invariant under \(\theta\). Then almost surely \(\Gamma=p\,\alpha_J+(1-p)\,\fl\alpha_J\) for some random \(p\in[0,1]\), with \(\alpha_J\) as in Theorem~\textup{\ref{th:limit}}. This applies to every limit in law of \((J,\Gamma'_n)\), where \(\Gamma'_n\) is the Gibbs measure on \(\Lambda_n\) whose free top is replaced by a boundary condition which is independent of \(J\) and whose law is invariant under rotations of the cylinder, such as all plus or i.i.d.\ signs. Hence for all these conditions and every finite \(A\) with \(|A|\) even the expectation \(\Gamma'_n(\sigma_A)\) of \(\sigma_A=\prod_{u\in A}\sigma_u\) converges in probability to \(\Gamma_J(\sigma_A)\).
\end{corollary}

The weight \(p\) can depend on the boundary condition, so the metastate can too. In the last statement the probability refers to the joint law of \(J\) and the boundary condition.

\begin{corollary}\label{co:number}
Let \(J\) be i.i.d.\ and \(0<\beta<\infty\). The number of pure states is almost surely constant, and it is \(1\), \(2\) or \(\infty\).
\end{corollary}

The last result concerns all boundary conditions at once. For \(A\subset\HH\) and an integer \(s\) let \(A_s=A+(s,0)\).

\begin{theorem}\label{th:all}
Let \(J\) be i.i.d.\ and \(0<\beta<\infty\). Let \(V_n=[-n,n]\times[0,n]\) with a free bottom row, and let \(I_n\) be the set of integers \(s\) with \(|s|\le n/2\). For every finite \(A\subset\HH\) with \(|A|\) even,
\begin{equation}\label{eq:finite}
 \E\,\max_\tau\frac1{|I_n|}\sum_{s\in I_n}\bigl|\gamma_{V_n,J}(\sigma_{A_s}\mid\tau)-\Gamma_J(\sigma_{A_s})\bigr|\longrightarrow0 ,
\end{equation}
where the maximum is over all choices of the spins next to \(V_n\) at its sides and its top. Moreover, for almost every \(J\) and every finite \(A\) with \(|A|\) even,
\begin{equation}\label{eq:infinite}
 \sup_{\Gamma\in\cG_J}\frac1N\sum_{0\le s<N}\bigl|\Gamma(\sigma_{A_s})-\Gamma_J(\sigma_{A_s})\bigr|\longrightarrow0\qquad(N\to\infty),
\end{equation}
and the same holds for the sum over \(-N\le s<0\).
\end{theorem}

In \eqref{eq:finite} the maximum is inside the expectation, so the boundary spins may be chosen with knowledge of all couplings. By \eqref{eq:infinite} the even correlations of an arbitrary Gibbs state agree with those of \(\Gamma_J\), up to an error that tends to zero, at all but a vanishing fraction of the positions along the bottom row. The restriction to even \(|A|\) is needed if \(\alpha_J\ne\fl\alpha_J\). Then \(\E|\alpha_J(\sigma_A)|>0\) for some odd \(A\), while \(\Gamma_J(\sigma_A)=0\), and \(\Gamma=\alpha_J\) violates the conclusion.

\subsection{What the results do not say}

\begin{itemize}
\item They do not decide whether there is long-range order, that is, whether \(\alpha_J\ne\fl\alpha_J\). If the two states coincide, the limit is one pure state in which all correlations of odd numbers of spins vanish. For the Edwards--Anderson model with symmetric couplings in two dimensions numerical work supports a transition at zero temperature only \cite{Fetal}. We prove nothing in this direction. For constant ferromagnetic couplings and large \(\beta\) the two states differ, by the Peierls argument.
\item They do not exclude infinitely many pure states. By Corollary~\ref{co:cov} pure states other than \(\alpha_J\) and \(\fl\alpha_J\), if there are any, cannot be selected in a horizontally covariant way, with or without additional randomness.
\item They do not concern the full plane \(\Z^2\), where the argument breaks down (Section~\ref{sec:hyp}). For statements on the full plane see Section~\ref{sec:earlier}.
\item They do not include zero temperature, which is the subject of \cite{ADNS}.
\end{itemize}

\subsection{Earlier work}\label{sec:earlier}

Arguin, Damron, Newman and Stein \cite{ADNS} proved the counterpart of Theorem~\ref{th:limit} at zero temperature. For couplings with a symmetric continuous law of unbounded support the ground state pairs of the same boxes converge in law, jointly with \(J\), and for almost every \(J\) the limit is carried by one pair of ground states. Arguin and Damron \cite{AD} showed that the number of all ground states on the half-plane is \(2\) or \(\infty\) almost surely. Corollary~\ref{co:number} is the counterpart at positive temperature. At zero temperature the pair of \cite{ADNS} is also selected by antiperiodic sides and by constant spins at the top, and, after averaging over horizontal translates, by free sides and by arbitrary fixed spins at the top that do not depend on the couplings \cite{Pei}. Corollary~\ref{co:cov} and Theorem~\ref{th:all} are related statements at positive temperature.

For the full plane at zero temperature, Newman and Stein \cite{NS01} proved that two ground state pairs drawn from periodic metastates are equal or differ by a single domain wall, that is, the dual edges across which their overlap changes sign form one connected set. For positive temperature, Arguin, Newman, Stein and Wehr \cite{ANSW} used fluctuations of free energy differences to restrict the possible Gibbs states in two dimensions.

The counterpart of Theorem~\ref{th:limit} for the full plane has been stated by Newman and Stein. For symmetric continuous laws with finite moments they state that at every positive temperature a periodic metastate is carried by at most one flip pair of pure states \cite[Section~XII]{NS24}, that this metastate does not depend on the subsequence, and that at zero temperature it is carried by one pair of ground states \cite[Theorems~6.3 and~6.4]{NS26}. Their arguments compare the fluctuations of (free) energy differences in a box with the size of its boundary. They are of a different kind, and we do not use them.

Abraham, Newman and Shlosman \cite{ANS} described all pure states of the homogeneous ferromagnet in the half-plane at low temperature when the boundary spins are plus on one side of a point of the boundary and minus on the other side. There are uncountably many. This boundary condition is not invariant under \(\theta\), and it is not free, so there is no conflict with our results. Klausen and Kravitz \cite{KK} showed that a translation-invariant and ergodic edge percolation measure on \(\Z^2\) with finitely many infinite clusters cannot have an infinite cluster and an infinite dual cluster in the same half-plane. Their measure lives on the whole plane. Here only the half-plane and its horizontal translations are available.

We found no earlier proof of the results above at positive temperature. The ingredients are known. What seems to be new is their combination.

\subsection{Idea of the proof}\label{sec:idea}

Suppose that \(\alpha\) and \(\alpha'\) are not in the same flip orbit, and let \(\sigma\) and \(\sigma'\) be independent samples of them. The overlap \(q_u=\sigma_u\sigma'_u\) divides \(\HH\) into clusters of constant sign. By disagreement percolation \cite{vdB}, two different Gibbs states for the same couplings produce an infinite cluster of sites with \(\sigma\ne\sigma'\). Applied to \((\alpha,\alpha')\) and to \((\fl\alpha,\alpha')\) this gives infinite clusters of both signs. At positive temperature every finite pattern of the overlap has positive conditional probability (finite energy). So with positive probability an infinite cluster of each sign reaches the bottom row near the origin. By horizontal invariance this happens at a positive density of places. In the half-plane, clusters that reach the bottom row separate each other (Figure~\ref{fig:strips}, right). The places at which a given infinite cluster reaches the bottom row are therefore not interrupted by another infinite cluster. Each place with both signs contributes a change from one infinite cluster to another, so there are linearly many infinite clusters. At every height their expected number per unit length has the same positive lower bound. Averaging over the height gives a translation-invariant field on \(\Z^2\) which has at least three infinite clusters with positive probability. The theorem of Burton and Keane \cite{BK} allows at most one infinite cluster of each sign, which is a contradiction.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.43,line cap=round]
\begin{scope}
\draw[gray!55,step=1] (-4,0) grid (4,4);
\fill[white] (-4.35,3.65) rectangle (-3.65,4.35);
\fill[white] (3.65,3.65) rectangle (4.35,4.35);
\draw[gray!55] (-4,3)--(-4,3.5) (-3.5,4)--(-3,4) (4,3)--(4,3.5) (3.5,4)--(3,4);
\draw[ink,line width=2pt] (-4,0)--(-4,3)--(-3,3)--(-3,4)--(-1,4);
\draw[minusc,line width=2pt] (4,0)--(4,2);
\draw[ink,line width=1.1pt,dashed] (-1,4)--(-1,5)--(0,5)--(0,6)--(-1,6)--(-1,7.2);
\draw[minusc,line width=1.1pt,dashed] (4,2)--(5,2)--(5,4)--(6,4)--(6,6)--(5,6)--(5,7.2);
\fill[ink] (-1,5) circle (0.17) node[left=2pt,font=\small] {$u$};
\fill[minusc] (5,2) circle (0.17) node[right=2pt,font=\small] {$v$};
\fill[ink] (-1,4) circle (0.17) node[below=3pt,fill=white,inner sep=1pt,font=\small] {$u'$};
\fill[minusc] (4,2) circle (0.17) node[left=4pt,fill=white,inner sep=1pt,font=\small] {$v'$};
\draw[thick] (-5.4,-0.55)--(6.8,-0.55);
\node[font=\small,fill=white,inner sep=1.5pt] at (0,1.5) {$D_k$};
\end{scope}
\begin{scope}[xshift=10.6cm]
\clip (-0.4,-0.9) rectangle (18.6,7.4);
\fill[ink!24] plot[smooth] coordinates {(0,-0.3) (0.3,2) (-0.3,4) (0.2,6) (0,7.2)} -- plot[smooth] coordinates {(2.9,7.2) (2.3,5.5) (2.9,3.5) (2.2,1.6) (2.6,-0.3)} -- cycle;
\fill[minusc!24] plot[smooth] coordinates {(2.6,-0.3) (2.2,1.6) (2.9,3.5) (2.3,5.5) (2.9,7.2)} -- plot[smooth] coordinates {(6.3,7.2) (6.9,5.5) (6.0,3.5) (6.6,1.6) (6.1,-0.3)} -- cycle;
\fill[ink!24] plot[smooth] coordinates {(6.1,-0.3) (6.6,1.6) (6.0,3.5) (6.9,5.5) (6.3,7.2)} -- plot[smooth] coordinates {(10.6,7.2) (10.1,5.5) (11.0,3.5) (10.3,1.6) (10.7,-0.3)} -- cycle;
\fill[minusc!24] plot[smooth] coordinates {(10.7,-0.3) (10.3,1.6) (11.0,3.5) (10.1,5.5) (10.6,7.2)} -- plot[smooth] coordinates {(14.4,7.2) (14.9,5.5) (14.0,3.5) (14.6,1.6) (14.2,-0.3)} -- cycle;
\fill[ink!24] plot[smooth] coordinates {(14.2,-0.3) (14.6,1.6) (14.0,3.5) (14.9,5.5) (14.4,7.2)} -- plot[smooth] coordinates {(18.2,7.2) (18.3,5.5) (17.8,3.5) (18.4,1.6) (18.0,-0.3)} -- cycle;
\fill[minusc!24] (1.1,-0.3) .. controls (0.9,0.9) and (1.9,0.9) .. (1.8,-0.3) -- cycle;
\fill[ink!24] (4,-0.3) .. controls (3.8,1.3) and (5.2,1.3) .. (5,-0.3) -- cycle;
\fill[ink!24] (4.4,3.1) ellipse (0.55 and 0.4);
\fill[minusc!24] (8.4,2.3) ellipse (0.7 and 0.5);
\fill[ink!24] (12.5,5.0) ellipse (0.5 and 0.6);
\fill[minusc!24] (16.2,-0.3) .. controls (15.8,1.5) and (17.4,1.2) .. (17.1,-0.3) -- cycle;
\draw[thick] (-0.4,-0.55)--(18.6,-0.55);
\draw[dashed] (-0.4,4.2)--(18.6,4.2);
\node[font=\small,anchor=south west,fill=white,inner sep=1.2pt] at (14.4,4.35) {height $h$};
\node[font=\small] at (1.3,5.6) {$+$};
\node[font=\small] at (4.5,5.6) {$-$};
\node[font=\small] at (8.4,5.6) {$+$};
\node[font=\small] at (12.4,2.4) {$-$};
\node[font=\small] at (16.2,2.4) {$+$};
\end{scope}
\end{tikzpicture}
\caption{Left: the change inside the box \(D_k\) in Step~2 of Section~\ref{sec:proof}, for \(k=4\). Two infinite paths with overlap \(+1\) and \(-1\) (dashed) end at the box. New overlap values along its inner boundary (thick) join them to the bottom row. Right: infinite clusters of the overlap that reach the bottom row separate each other. Finite clusters occur as well.}
\label{fig:strips}
\end{figure}

This is the scheme of \cite{ADNS} with three changes, listed in Table~\ref{tab:steps}. The planar counting and the average over heights are taken over from Propositions~3.4 and~3.5 there.

\begin{table}[t]
\centering\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.33\textwidth}>{\raggedright\arraybackslash}p{0.32\textwidth}@{}}
\toprule
Step & Zero temperature \cite{ADNS} & Positive temperature \\
\midrule
Reach the bottom row & change of couplings, with the excitation metastate & change of spins in a box (finite energy) \\
Objects counted there & domain walls. A wall with two ends on the bottom row has energy of the wrong sign in one ground state & infinite clusters of the overlap. Finite clusters occur and are not counted \\
Bound in the full plane & at most one domain wall \cite{NS01} & at most one infinite cluster of each sign \cite{BK} \\
\bottomrule
\end{tabular}
\caption{The steps in which the proof differs from the one at zero temperature.}
\label{tab:steps}
\end{table}

\section{Preliminaries}\label{sec:prelim}

The first lemma is due to van den Berg \cite{vdB}, see also \cite[Proposition~7.10]{GHM}. We include a proof because we use it in infinite volume, for fixed couplings and without any other assumption.

\begin{lemma}[disagreement percolation]\label{le:dis}
Fix \(J\), let \(\alpha,\alpha'\in\cG_J\), and let \((\sigma,\sigma')\) have the law \(\alpha\otimes\alpha'\). If almost surely the set \(\{u:\sigma_u\neq\sigma'_u\}\) has no infinite connected component, then \(\alpha=\alpha'\).
\end{lemma}
\begin{proof}
Let \(f\) be a function of the spins in a finite set \(S_0\), and let \(\varepsilon>0\). For a finite set \(\Lambda\supset S_0\) let \(D\) be the union of those components of \(\{u\in\Lambda:\sigma_u\ne\sigma'_u\}\) which contain a site with a neighbour in \(\Lambda^c\). The event \(\{D\cap S_0\ne\emptyset\}\) decreases when \(\Lambda\) grows. If it occurs for every \(\Lambda\), then a component of \(\{\sigma\ne\sigma'\}\) that meets \(S_0\) is infinite, because the graph is locally finite. So we can choose \(\Lambda\) with \(\Prob(D\cap S_0\ne\emptyset)\le\varepsilon\).

Let \(\partial D\) be the set of sites of \(\Lambda\setminus D\) with a neighbour in \(D\cup\Lambda^c\), and let \(S=\Lambda\setminus(D\cup\partial D)\). On \(\partial D\) we have \(\sigma=\sigma'\), since a site of disagreement there would belong to \(D\). For a fixed set \(D_0\) the event \(\{D=D_0\}\) is determined by the configurations on \(\Lambda^c\cup D_0\cup\partial D_0\), hence by those outside \(S\). All neighbours of \(S\) are in \(S\cup\partial D\). So, given \(D\) and the configurations outside \(S\), the restrictions \(\sigma_S\) and \(\sigma'_S\) are independent with the same law \(\gamma_{S,J}(\,\cdot\mid\sigma)\). If \(D\cap S_0=\emptyset\), then \(S_0\subset S\cup\partial D\), and the conditional expectations of \(f(\sigma)\) and \(f(\sigma')\) agree. Therefore \(|\alpha(f)-\alpha'(f)|\le2\varepsilon\|f\|_\infty\).
\end{proof}

\begin{lemma}\label{le:tail}
If \(\alpha,\alpha'\in\ex\cG_J\), then every event in the tail \(\sigma\)-field of the pair \((\sigma,\sigma')\) has probability \(0\) or \(1\) under \(\alpha\otimes\alpha'\).
\end{lemma}
\begin{proof}
An extreme Gibbs state \(\alpha\) has short-range correlations \cite[Theorem~6.58]{FV}: for every local event \(A\) and \(\varepsilon>0\) there is a finite \(\Lambda\) with \(|\alpha(A\cap B)-\alpha(A)\alpha(B)|\le\varepsilon\) for all events \(B\) that depend on the spins outside \(\Lambda\). The same holds for \(\alpha'\). For local events \(A,A'\) and an event \(B\) that depends on the pair outside \(\Lambda\), apply this to the sections of \(B\), first in \(\sigma\) and then in \(\sigma'\). This gives
\[
 \bigl|(\alpha\otimes\alpha')\bigl((A\times A')\cap B\bigr)-\alpha(A)\,\alpha'(A')\,(\alpha\otimes\alpha')(B)\bigr|\le2\varepsilon .
\]
So a tail event \(B\) is independent of all events \(A\times A'\) with local \(A\), \(A'\), hence of every event, and of itself.
\end{proof}

The book \cite{FV} works on \(\Z^d\). Its results apply to \(\HH\) if we give coupling \(0\) to the other edges of \(\Z^2\). The spins outside \(\HH\) are then independent fair signs in every Gibbs state, and they are independent of those in \(\HH\). For general graphs see \cite[Chapter~7]{Ge}.

\begin{theorem}[Burton and Keane \cite{BK}]\label{th:BK}
Let \(\xi\in\{0,1\}^{\Z^2}\) be random with a law that is invariant under all translations of \(\Z^2\), and suppose that almost surely \(0<\Prob(\xi_0=1\mid\xi_u,u\neq0)<1\). Then almost surely \(\{\xi=1\}\) has at most one infinite connected component.
\end{theorem}

See \cite[Theorem~5.17]{GHM} for this form. The hypothesis there is that every pattern in every finite set has positive conditional probability. This follows from the condition at one site and translation invariance, by changing the sites one at a time. Ergodicity is not needed, because almost every ergodic component of the law has the same conditional probabilities.

\section{Proof of Theorem~\ref{th:pair}}\label{sec:proof}

Suppose that \(\Prob(\alpha'\notin\{\alpha,\fl\alpha\})>0\). Given \((J,\alpha,\alpha')\) let \((\sigma,\sigma')\) have the law \(\alpha\otimes\alpha'\), and put \(q_u=\sigma_u\sigma'_u\). Let \(\bP\) be the law of \((J,\alpha,\alpha',\sigma,\sigma')\). It is invariant under \(\theta\). A \emph{cluster} is a connected component of \(\{q=1\}\) or of \(\{q=-1\}\) in \(\HH\).

\medskip\noindent\textbf{Step 0: finite energy.} Let \(\Delta\subset\HH\) be finite. Given \(J\) and the pair \((\sigma,\sigma')\) outside \(\Delta\), the pair inside \(\Delta\) has the law \(\gamma_{\Delta,J}(\,\cdot\mid\sigma)\otimes\gamma_{\Delta,J}(\,\cdot\mid\sigma')\). This is true given \((J,\alpha,\alpha')\) as well, and the kernel does not depend on \(\alpha\) and \(\alpha'\). Since \(\beta\) and all couplings are finite, every configuration of the pair in \(\Delta\), and hence every pattern of \(q\) in \(\Delta\), has positive conditional probability.

\medskip\noindent\textbf{Step 1: both signs percolate.} \emph{On the event \(\{\alpha'\notin\{\alpha,\fl\alpha\}\}\) there are almost surely an infinite cluster with \(q=1\) and an infinite cluster with \(q=-1\).}

Fix \(J,\alpha,\alpha'\) in this event. Since \(\alpha\ne\alpha'\), Lemma~\ref{le:dis} shows that \(\{q=-1\}\) has an infinite component with positive \((\alpha\otimes\alpha')\)-probability. The existence of an infinite component is a tail event, because removing finitely many sites from an infinite connected locally finite graph leaves an infinite component. By Lemma~\ref{le:tail} it has probability \(1\). For the other sign note that \(-\sigma\) has the law \(\fl\alpha\in\cG_J\) and that \(\{-\sigma\neq\sigma'\}=\{q=1\}\). Since \(\fl\alpha\ne\alpha'\), Lemma~\ref{le:dis} applied to \(\fl\alpha\) and \(\alpha'\) shows that \(\{q=1\}\) has an infinite component with positive probability, and Lemma~\ref{le:tail} again gives probability \(1\).

\medskip\noindent\textbf{Step 2: both signs reach the bottom row.} \emph{There is \(k\ge2\) such that the event
\[
 F=\{(-k,0)\text{ and }(k,0)\text{ are in infinite clusters of opposite signs}\}
\]
has probability \(p_0:=\bP(F)>0\).}

Let \(D_k\) be the box \([-k,k]\times[0,k]\) without its two upper corners \((\pm k,k)\) (Figure~\ref{fig:strips}, left). By Step~1 there is \(k\ge2\) such that with positive probability \(D_k\) meets an infinite cluster of each sign. When this happens, take in each of the two clusters an infinite self-avoiding path that starts in \(D_k\), and consider it after its last visit to \(D_k\). This gives two sites \(u\) and \(v\) outside \(D_k\), both adjacent to \(D_k\), such that \(u\) is the first site of an infinite path in \(\HH\setminus D_k\) with \(q=1\) and \(v\) is the first site of such a path with \(q=-1\). There are finitely many pairs \((u,v)\), so for some fixed \(u\neq v\) this event has positive probability. Call it \(\mathcal A_{u,v}\). It is determined by the pair \((\sigma,\sigma')\) outside \(D_k\).

Let \(\pi\) be the self-avoiding path in \(D_k\) that goes from \((-k,0)\) up to \((-k,k-1)\), then through \((-k+1,k-1)\) to \((-k+1,k)\), along the top row to \((k-1,k)\), then through \((k-1,k-1)\) to \((k,k-1)\), and down to \((k,0)\). It contains all sites of \(D_k\) that have a neighbour in \(\HH\setminus D_k\). A site outside \(D_k\) that is adjacent to \(D_k\) has one neighbour in \(D_k\), except for the two corners \((\pm k,k)\), which have two each. Different sites that are not corners have different neighbours, and the two corners have no common neighbour. So we can choose neighbours \(u'\) of \(u\) and \(v'\) of \(v\) on \(\pi\) with \(u'\ne v'\).

Suppose that \(u'\) comes before \(v'\) on \(\pi\). Consider the pattern in \(D_k\) with \(q=1\) on the part of \(\pi\) from \((-k,0)\) to \(u'\), with \(q=-1\) on the part from \(v'\) to \((k,0)\), and with \(q=1\) at all other sites of \(D_k\). By Step~0 it has positive conditional probability given \(J\) and the pair outside \(D_k\). If it occurs together with \(\mathcal A_{u,v}\), then \((-k,0)\) is joined to infinity through \(u\) by sites with \(q=1\), and \((k,0)\) through \(v\) by sites with \(q=-1\), so \(F\) occurs. If \(v'\) comes first, exchange the two signs on the two parts of \(\pi\).

\medskip\noindent\textbf{Step 3: linearly many infinite clusters at the bottom row.} For \(h\ge0\) let \(N_{n,h}\) be the number of infinite clusters that meet \([-n,n]\times\{h\}\). We show that
\begin{equation}\label{eq:N0}
 \bE N_{n,0}\ge p_0\Bigl\lfloor\frac{2n+1}{2k+1}\Bigr\rfloor .
\end{equation}

\emph{Claim. Let \(a<b<c\) be integers. If \((a,0)\) and \((c,0)\) are in the same cluster \(C\) and \((b,0)\) is in another cluster \(C'\), then \(C'\) is finite.} Join \((a,0)\) to \((c,0)\) by a self-avoiding path in \(C\), and close it by the straight segments through \((a,-\frac12)\) and \((c,-\frac12)\). This is a Jordan curve. The vertical segment from \((b,0)\) to \((b,-\frac12)\) meets it only at its lower end, which is an inner point of the bottom side of the curve. So \((b,0)\) lies inside. The cluster \(C'\) is connected and has no site on the curve, and edges of \(\HH\) meet only at common ends. So \(C'\) stays inside and is finite.

Divide \([-n,n]\) into \(\lfloor(2n+1)/(2k+1)\rfloor\) blocks of \(2k+1\) consecutive integers and a remainder. A block with centre \(s\) is \emph{good} if the translate of \(F\) by \((s,0)\) occurs. List from left to right the sites of \([-n,n]\times\{0\}\) that are in infinite clusters, and label each with its cluster. By the claim each label occupies consecutive places in the list. In a good block two different labels occur, so the label changes inside it. Hence the number of labels is at least the number of good blocks. By invariance under \(\theta\) each block is good with probability \(p_0\), and \eqref{eq:N0} follows.

\medskip\noindent\textbf{Step 4: they persist at every height.} For all \(n\) and \(h\),
\begin{equation}\label{eq:Nh}
 N_{n,h}\ge N_{n,0}-2h .
\end{equation}
Let \(C\) be an infinite cluster that meets \([-n,n]\times\{0\}\) but not \([-n,n]\times\{h\}\), so \(h\ge1\). It contains a path from the first of these sets to a site outside \([-n,n]\times[0,h-1]\). The first site of the path outside this box is not in \([-n,n]\times\{h\}\), so it is one of the \(2h\) sites \((\pm(n+1),y)\) with \(0\le y\le h-1\). Different clusters use different sites, and \eqref{eq:Nh} follows.

For \(L\ge1\) let \(M_{L,h}\) be the number of infinite clusters that meet \(\{1,\dots,L\}\times\{h\}\). Let \(2n+1=mL\) with \(m\) and \(L\) odd. By invariance, \eqref{eq:N0} and \eqref{eq:Nh},
\[
 m\,\bE M_{L,h}\ge\bE N_{n,h}\ge p_0\Bigl\lfloor\frac{mL}{2k+1}\Bigr\rfloor-2h .
\]
Divide by \(m\) and let \(m\to\infty\) with \(h\) and \(L\) fixed. This gives \(\bE M_{L,h}\ge p_0L/(2k+1)\) for every \(h\). Fix an odd \(L\ge3(2k+1)/p_0\). Then \(3\le\bE M_{L,h}\le2+L\,\bP(M_{L,h}\ge3)\), because \(M_{L,h}\le L\), and so
\begin{equation}\label{eq:three}
 \bP(M_{L,h}\ge3)\ge\frac1L\qquad\text{for every }h\ge0 .
\end{equation}

\medskip\noindent\textbf{Step 5: a translation-invariant limit on \(\Z^2\).} Let \(\bP_h\) be the law of \((J,\sigma,\sigma')\) seen from \((0,h)\), that is, after the translation that takes \((0,h)\) to the origin. It is a law on the half-plane \(\{y\ge-h\}\), which we extend to \(\Z^2\) by zero couplings and plus spins. Let \(\bQ_K=K^{-1}\sum_{h=1}^K\bP_h\). By (H2) the sequence \((\bQ_K)\) is tight. Let \(\bQ\) be a weak limit along a subsequence. It is a law of couplings on \(E(\Z^2)\) and of a pair of spin configurations on \(\Z^2\), again written \((J,\sigma,\sigma')\), and \(q=\sigma\sigma'\) as before.

(a) \(\bQ\) is invariant under all translations of \(\Z^2\). For horizontal translations this holds since each \(\bP_h\) is invariant. For the vertical translation by one step, let \(g\) be a bounded function of couplings and spins at heights \(|y|\le r\). The \(\bQ_K\)-expectations of \(g\) and of its translate differ by \(O((1+r)\|g\|_\infty/K)\), because \(\bP_{h}\) translated by one step is \(\bP_{h+1}\) on windows inside the half-plane.

(b) Under \(\bQ\), given \(J\) and the pair \((\sigma,\sigma')\) outside a finite set \(\Delta\subset\Z^2\), the pair inside \(\Delta\) has the law \(\gamma_{\Delta,J}(\,\cdot\mid\sigma)\otimes\gamma_{\Delta,J}(\,\cdot\mid\sigma')\), where \(\gamma\) is now defined by \eqref{eq:spec} on \(\Z^2\). To see this, let \(f\) be a function of the pair in \(\Delta\) and \(g\) a bounded continuous function of finitely many couplings and of finitely many spins outside \(\Delta\). For large \(h\) Step~0 gives
\[
 \int fg\,d\bP_h=\int(\gamma_{\Delta,J}\otimes\gamma_{\Delta,J})(f)\,g\,d\bP_h .
\]
The integrand on the right is a bounded continuous function of finitely many couplings and spins, so the identity passes to \(\bQ\).

(c) For \(R>L\) let \(B_R=[-R,R]^2\), and let \(W_R\) be the event that there are three sites in \(\{1,\dots,L\}\times\{0\}\) such that each is joined to the inner boundary of \(B_R\) by a path in \(B_R\) on which \(q\) is constant, and no two of them are joined to each other by such a path in \(B_R\). If \(h>R\) and \(M_{L,h}\ge3\), then \(W_R\) occurs in the picture seen from \((0,h)\): choose one site from each of three different infinite clusters. Since \(W_R\) depends on finitely many spins, \eqref{eq:three} gives \(\bQ(W_R)\ge1/L\) for every \(R>L\). For a fixed triple of sites the property that defines \(W_R\) becomes stronger when \(R\) grows, and there are finitely many triples. So \(\bQ(\bigcap_RW_R)\ge1/L\), and on this event one triple has the property for all \(R\). Its three sites are then in three different infinite components of the sets \(\{q=1\}\) and \(\{q=-1\}\) in \(\Z^2\).

\medskip\noindent\textbf{Step 6: contradiction.} By (a) the law of \(q\) under \(\bQ\) is invariant under all translations of \(\Z^2\). By (b), almost surely \(0<\bQ(q_0=1\mid J,(\sigma_u,\sigma'_u)_{u\ne0})<1\). The conditional expectation of this variable given \((q_u)_{u\neq0}\) is also strictly between \(0\) and \(1\). So Theorem~\ref{th:BK} applies to \(\{q=1\}\) and to \(\{q=-1\}\). Under \(\bQ\) there are almost surely at most two infinite components in all, which contradicts \(\bQ(\bigcap_RW_R)\ge1/L>0\). This proves Theorem~\ref{th:pair}.\qed

\begin{remark}
If \(L\ge5(2k+1)/p_0\), the same steps give five infinite components with positive probability, hence three of the same sign that meet a fixed box. So one needs only the part of the argument of \cite{BK} that excludes three or more infinite clusters.
\end{remark}

\section{Proofs of the other results}\label{sec:other}

\subsection{Theorem~\ref{th:limit}}

\emph{Pure states sampled from a Gibbs state.} Let \((J,\Gamma)\) be random with \(\Gamma\in\cG_J\) almost surely and a law invariant under \(\theta\). Let \(\tau\) have the law \(\Gamma\) given \((J,\Gamma)\). By \cite[Section~6.8]{FV} (see also \cite[Theorem~7.26]{Ge}) the limits
\[
 \alpha(f)=\lim_{m\to\infty}\gamma_{[-m,m]\times[0,m],J}(f\mid\tau),\qquad f\text{ local},
\]
exist almost surely and define a state \(\alpha\in\ex\cG_J\). Its law \(w_\Gamma\) given \((J,\Gamma)\) is the unique law on \(\ex\cG_J\) with \(\Gamma=\int\alpha\,w_\Gamma(d\alpha)\). The limit \(\alpha(f)\) is a version of the conditional expectation of \(f\) under \(\Gamma\) given the tail \(\sigma\)-field, so boxes with another centre give the same limit almost surely. Hence the law of \((J,\Gamma,\alpha)\) is invariant under \(\theta\).

\begin{proof}[Proof of Theorem~\ref{th:limit}]
The space of probability measures on \(\{-1,1\}^{\HH}\) is compact and the law of \(J\) is fixed, so the laws of \((J,\Gamma_{n,J})\) are tight. Let \((J,\Gamma)\) have a limit law. The set \(\{(J,\Gamma):\Gamma\in\cG_J\}\) is closed, because \(\gamma_{\Delta,J}(f\mid\tau)\) is a continuous function of finitely many couplings and spins for local \(f\). The DLR equation in \(\Delta\) holds for \(\Gamma_{n,J}\) when \(n\) is large. So \(\Gamma\in\cG_J\) almost surely. The limit law is invariant under \(\theta\), because the law of the finite system is invariant under rotations of the cylinder. Indeed, for a fixed window \(W\) and large \(n\) the rotation by one step maps \(W\) to \(W+(1,0)\), and neither meets the edges that close the cylinder.

Consider two such limits, and let \(\kappa_J\) and \(\kappa'_J\) be the conditional laws of \(\Gamma\) given \(J\). Take \(\Gamma\) and \(\Gamma'\) independent given \(J\) with these laws, and then independent \(\alpha\) and \(\alpha'\) with the laws \(w_\Gamma\) and \(w_{\Gamma'}\). The law of \((J,\alpha,\alpha')\) is invariant under \(\theta\). By Theorem~\ref{th:pair}, \(\alpha'\in\{\alpha,\fl\alpha\}\) almost surely. Given \(J\) the states \(\alpha\) and \(\alpha'\) are independent. So for almost every \(J\) there is one flip orbit \(\{\alpha_J,\fl\alpha_J\}\) that contains both almost surely. If its two elements differ, we let \(\alpha_J\) be the one for which the first nonzero number among the \(\alpha_J(\sigma_A)\) with \(|A|\) odd, in a fixed enumeration of the finite sets \(A\), is positive. Then \(\alpha_J\) is a measurable function of \(J\). The measures \(\Gamma_{n,J}\) are invariant under the flip in every fixed window when \(n\) is large. So \(\Gamma\) and \(\Gamma'\) are invariant under the flip, and so are \(w_\Gamma\) and \(w_{\Gamma'}\). Hence \(\Gamma=\Gamma'=\frac12(\alpha_J+\fl\alpha_J)=:\Gamma_J\) almost surely.

This shows that \((J,\Gamma_{n,J})\) converges in law to \((J,\Gamma_J)\). Let \(f\) be local and \(\delta>0\), and choose a bounded continuous function \(g\) of \(J\) with \(\E|\Gamma_J(f)-g(J)|<\delta\). Then \(\E|\Gamma_{n,J}(f)-g(J)|\to\E|\Gamma_J(f)-g(J)|<\delta\), so \(\limsup_n\E|\Gamma_{n,J}(f)-\Gamma_J(f)|\le2\delta\). This gives convergence in probability.
\end{proof}

\subsection{Corollaries~\ref{co:cov} and~\ref{co:number}}

\begin{proof}[Proof of Corollary~\ref{co:cov}]
Given \((J,\Gamma)\) let \(\alpha\) have the law \(w_\Gamma\) and, independently, let \(\alpha'\) be \(\alpha_J\) or \(\fl\alpha_J\) with probability \(\frac12\) each. By uniqueness \(\Gamma_{\theta J}=\theta\Gamma_J\) almost surely, and the law of \(\alpha'\) given \(J\) is \(w_{\Gamma_J}\). So the law of \((J,\alpha,\alpha')\) is invariant under \(\theta\), and Theorem~\ref{th:pair} gives \(w_\Gamma(\{\alpha_J,\fl\alpha_J\})=1\). For the stated conditions at the top, a limit law of \((J,\Gamma'_n)\) is carried by \(\{\Gamma\in\cG_J\}\) and invariant under \(\theta\), as in the proof of Theorem~\ref{th:limit}. If \(|A|\) is even, then \(\alpha_J(\sigma_A)=\fl\alpha_J(\sigma_A)\), so \(\Gamma(\sigma_A)=\Gamma_J(\sigma_A)\) for every limit, and convergence in probability follows as before.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{co:number}]
The set \(\{(J,\alpha):\alpha\in\ex\cG_J\}\) is Borel. Indeed, \(\{\alpha\in\cG_J\}\) is closed, and by the description of \(w_\Gamma\) above a state \(\alpha\in\cG_J\) is extreme if and only if \(\int|\gamma_{[-m,m]\times[0,m],J}(f\mid\tau)-\alpha(f)|^2\,\alpha(d\tau)\to0\) for each \(f=\sigma_A\) with finite \(A\). For every \(r\) the set of \(J\) with \(|\ex\cG_J|\ge r\) is the projection of a Borel set, hence measurable for the completed \(\sigma\)-field, and it is invariant under \(\theta\). By ergodicity of i.i.d.\ couplings \(|\ex\cG_J|\) is almost surely constant. Suppose that it is a finite number \(r\). By the Lusin--Novikov theorem the sets \(\ex\cG_J\) have a Borel enumeration for \(J\) in a set of full measure. As in \cite{AD}, let \(\alpha\) and \(\alpha'\) be independent and uniform on \(\ex\cG_J\) given \(J\). Since \(\ex\cG_{\theta J}=\theta(\ex\cG_J)\), the law of \((J,\alpha,\alpha')\) is invariant under \(\theta\). By Theorem~\ref{th:pair} any two elements of \(\ex\cG_J\) are in the same flip orbit, so \(r\le2\).
\end{proof}

\subsection{Theorem~\ref{th:all}}

\begin{proof}[Proof of \eqref{eq:finite}]
There are finitely many \(\tau\). Let \(\tau_n=\tau_n(J)\) be the first one, in a fixed order, that attains the maximum. Let \(s\) be uniform on \(I_n\) and independent of \(J\). Let \(J^s\) and \(\Gamma_n^s\) be \(J\) and \(\gamma_{V_n,J}(\,\cdot\mid\tau_n)\), extended by plus spins beyond the boundary, seen from \((s,0)\). For each \(s\) the law of \(J^s\) is the law of \(J\), so the laws of \((J^s,\Gamma^s_n)\) are tight. Let \((J,\Gamma)\) have a limit law.

We have \(\Gamma\in\cG_J\) almost surely. Indeed, for fixed \(J\) and every \(\tau\) the measure \(\gamma_{V_n,J}(\,\cdot\mid\tau)\) satisfies the DLR equation in each \(\Delta\subset V_n\), so the dependence of \(\tau_n\) on \(J\) does no harm, and the part of \(\HH\) seen from \((s,0)\) contains \([-n/2,n/2]\times[0,n]\).

The limit law is invariant under \(\theta\). Indeed, \((J^{s+1},\Gamma_n^{s+1})\) is \((J^s,\Gamma_n^s)\) shifted by one step, with the same \(\tau_n(J)\), and the uniform laws of \(s\) and of \(s+1\) differ by at most \(2/|I_n|\) in total variation.

By Corollary~\ref{co:cov}, \(\Gamma(\sigma_A)=\Gamma_J(\sigma_A)=:\Phi(J)\) almost surely. Let \(\delta>0\), and let \(g\) be bounded and continuous with \(\E|\Phi(J)-g(J)|<\delta\). Every limit law gives the same value, so \(\E|\Gamma_n^s(\sigma_A)-g(J^s)|\to\E|\Phi(J)-g(J)|<\delta\) along the full sequence. Also \(\E|\Phi(J^s)-g(J^s)|<\delta\), because \(J^s\) has the law of \(J\). So \(\limsup_n\E|\Gamma^s_n(\sigma_A)-\Phi(J^s)|\le2\delta\). Since \(\Gamma_{\theta J}=\theta\Gamma_J\), we have \(\Phi(J^s)=\Gamma_J(\sigma_{A_s})\), and this expectation is the one in \eqref{eq:finite}.
\end{proof}

\begin{proof}[Proof of \eqref{eq:infinite}]
For integers \(a<b\) let
\[
 S_{a,b}(J)=\sup_{\Gamma\in\cG_J}\sum_{a\le s<b}\bigl|\Gamma(\sigma_{A_s})-\Gamma_J(\sigma_{A_s})\bigr| .
\]
It is measurable, since \(\{(J,\Gamma):\Gamma\in\cG_J\}\) is closed and the space of measures is compact. It is subadditive, \(S_{a,c}\le S_{a,b}+S_{b,c}\), stationary under \(\theta\), and between \(0\) and \(2(b-a)\). Let \(\Gamma\in\cG_J\). For large \(n\) and all \(s\in I_n\) we have \(\Gamma(\sigma_{A_s})=\int\gamma_{V_n,J}(\sigma_{A_s}\mid\tau)\,\Gamma(d\tau)\). So the average of \(|\Gamma(\sigma_{A_s})-\Gamma_J(\sigma_{A_s})|\) over \(s\in I_n\) is at most the maximum in \eqref{eq:finite}. This holds for all \(\Gamma\in\cG_J\) at once. By \eqref{eq:finite} and stationarity \(\E S_{0,N}/N\to0\) along the sequence \(N=|I_n|\), hence along all \(N\), since the limit exists by subadditivity. The shift \(\theta\) is ergodic for i.i.d.\ couplings. By Kingman's theorem \cite{Ki} (see also \cite[Theorem~14.44]{LP} for superadditive arrays, applied to \(-S\)), \(S_{0,N}/N\) converges almost surely to \(\lim_N\E S_{0,N}/N=0\). For \(S_{-N,0}\) reflect the indices. There are countably many sets \(A\).
\end{proof}

\section{The role of the hypotheses}\label{sec:hyp}

\emph{Free bottom row.} Let \(J=1\) in \(\HH\), fix plus spins in the row below the bottom row, and couple them to it with a constant \(w\in(0,1)\). Consider the limits of the finite-volume states with plus and with minus spins at the sides and the top. By monotonicity these limits exist, are pure and are invariant under \(\theta\). For large \(\beta\) the first is mostly plus and the second mostly minus. For the second one use a Peierls estimate. A contour of \(b\) edges, of which \(f\) are edges to the fixed spins, costs at least \(2(b-f)-2wf\), and \(f\le b/2\), so it costs at least \((1-w)b\). The two states are not related by the flip, under which \(\cG_J\) is no longer invariant. The second half of Step~1 fails.

\emph{Tightness.} Condition (H2) cannot be dropped. Let the horizontal couplings be \(0\), and let the coupling of \(\{(x,y),(x,y+1)\}\) be \(y+1\). The columns are independent, and since \(\prod_y\tanh(\beta(y+1))>0\) each of them has two pure states. Choose the sign of each column by independent fair coins, once for \(\alpha\) and once for \(\alpha'\). The law of \((J,\alpha,\alpha')\) is invariant under \(\theta\), and \(\alpha'\notin\{\alpha,\fl\alpha\}\) almost surely. Steps~0 to~4 go through. Step~5 fails.

\emph{Planarity} is used in the claim in Step~3. We claim nothing for slabs or for half-spaces in higher dimensions.

\emph{The full plane.} On \(\Z^2\) the argument stops after Step~1. There the theorem of Burton and Keane allows one infinite cluster of each sign, and there is no bottom row that produces more of them. Translation invariance and finite energy do not exclude two such clusters in general, as an example of H\"aggstr\"om and Mester \cite{HM} shows. Symmetry between the signs does not help, because one can flip all signs of their example with probability \(\frac12\) (the resulting law need not be ergodic). An argument for the full plane needs further information on the model.

\section*{AI assistance}
AI tools were used to find the proofs, search the literature, run small numerical checks of the combinatorial steps, carry out separate informal checks of the arguments and draft the manuscript. These checks do not constitute peer review or formal verification.

\end{document}